\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{graphicx}
\usepackage{booktabs,longtable,array}
\usepackage[skip=6pt]{caption}
\usepackage{placeins}
\usepackage{float}
\usepackage{needspace}
\usepackage{etoolbox}
\makeatletter
\patchcmd\LT@output{\vss}{\vskip\z@\@plus1fil\@minus\normalbaselineskip}{}{}
\patchcmd\LT@output{\vss}{\vskip\z@\@plus1fil\@minus\normalbaselineskip}{}{}
\makeatother
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\title{Extending Ciura's Shellsort Gaps: Best-Found Average-Case Sequences for Arrays of up to $10^9$ Elements}
\author{Michael Dokken\\ \small Independent researcher\\ \small \texttt{mkdokken@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Ciura (2001) found by computer search the gap sequence 1, 4, 10, 23, 57, 132, 301, 701, still the usual starting point for a Shellsort that minimizes the average number of comparisons. His search stopped at arrays of a few thousand elements. We continue it to $N = 10^9$. Ciura rated a middle gap by appending two random larger gaps with ratios drawn from (2, 3); we observe that this favours gaps that are slightly too large, and that drawing the two ratios from [2.5, 2.9] and [2.7, 3.3] reduces the bias. With this change, and with the last three or four gaps optimized separately for each array size, we obtain best-found sequences for 27 sizes from $N = 16$ to $N = 10^9$. For $N \ge 100\,000$ the best sequences found continue 301 with 644 instead of 701. The two families differ by only 1 to 7 parts in 100\,000, and the 701 family is ahead at $N = 30\,000$ and 50\,000. The fixed-$N$ sequences use 0.2\% to 0.4\% fewer comparisons than the best general-purpose sequences truncated to $N$, mostly owing to the tuned last gaps. All results are experimental; for $N > 362$ no sequence is claimed to be optimal.
\end{abstract}

\section{Introduction}\label{sec:1}

Shellsort \cite{shell} sorts an array by a series of insertion-sort passes over elements a fixed distance, the \emph{gap}, apart, with the gaps decreasing to 1. Its performance depends on the gap sequence, and the best sequence is not known. Whether some sequence attains $\Theta(N \log N)$ comparisons on the average was long open \cite{jlv}; a recent preprint of Du and Wan \cite{duwan} claims that for every $N$ one does.

The best sequences known have been found by experiment, most notably by Ciura \cite{ciura}. He determined the sequences that minimize the average number of comparisons for $N = 128$ and $N = 1000$, and then the beginning 1, 4, 10, 23, 57, 132, 301, 701, which he conjectured to be optimal for larger arrays. These eight gaps suffice for a few thousand elements, and many extensions have been proposed since: multiplying repeatedly by about 2.25; tuned formulas \cite{lee,skean}; and sequences found by search in an online sorting community, which continue 701 with 1636 or 1524 \cite{informal}. To our knowledge the last were the best published sequences for the average case on large arrays.

This paper follows Ciura's method and pushes it to much larger arrays. It contributes:

\begin{enumerate}
\item a modification of Ciura's score for middle gaps that reduces its bias toward large gaps (Section 3);
\item best-found sequences for fixed array sizes from 16 to $10^9$ (Section 5.1);
\item the gap 644 as an alternative to 701 after 301 (Section 5.2);
\item the best sequences found in the closest competing families (Section 5.3), and a comparison with earlier sequences (Section 5.4).
\end{enumerate}

We give no formula for the gaps and no proof about the running time.

\section{Preliminaries}\label{sec:2}

Let $h_0 = 1 < h_1 < \dots < h_{t-1} < N$ be the gaps. Shellsort makes $t$ passes, for the gaps from $h_{t-1}$ down to $h_0$; the pass for gap $h$ sorts by straight insertion each of the $h$ subarrays of elements $h$ positions apart.

Following Ciura, who showed that comparisons predict the running time better than moves do, we measure a sequence by its average number of key comparisons on uniformly random permutations, estimated by sampling. Values are given as mean \ensuremath{\pm} half-width of a 95\% confidence interval. Tabulated values for different sequences were measured on independent permutations.

We distinguish \emph{fixed-$N$ sequences}, chosen for one array size, from \emph{general-purpose sequences}, which are truncated to the gaps below $N$. In a fixed-$N$ sequence the last three or four gaps are tuned to $N$; the earlier ones, the \emph{middle gaps}, are those that carry over to larger sizes.

\section{Scoring middle gaps}\label{sec:3}

\subsection{Ciura's score}\label{sec:3.1}

For large arrays a search over complete sequences is out of reach. Ciura's way out rests on an observation that our experiments confirm at every size: the largest gaps play a minor role, and gaps that are good in the middle of a sequence for one $N$ remain good for larger $N$.

To rate an eight-gap beginning, Ciura appended random endings $h_8 \in (2h_7, 3h_7)$, $h_9 \in (2h_8, 3h_8)$, sorted 8000 elements with each ten-gap sequence, and recorded how often the result passed a statistical test for a low number of comparisons. The random endings stand in for the unknown larger gaps. At the top of his list (his Table 4) were 301, 758 and 301, 701, in that order. He nevertheless recommended 701, from experience with larger arrays.

\subsection{A less biased score}\label{sec:3.2}

The score of a candidate depends on the distribution of the gaps appended to it, and ratios uniform in (2, 3) are not typical of how good sequences end. In the best fixed-$N$ sequences (Table 2), the last middle gap is followed by ratios of about 2.4 and then about 3.5. When the appended ratios are often close to 2, larger candidates are favoured.

We therefore draw the two trailing gaps as
\[ g' \in [2.5\,g,\ 2.9\,g], \qquad g'' \in [2.7\,g',\ 3.3\,g'] \]
where $g$ is the candidate, and sort $N = 8000 \cdot h/301$ elements, where $h$ is the gap before the candidate, which keeps the proportions of Ciura's experiment. The score is the mean number of comparisons over random endings and random permutations. These ranges were chosen by trial: of the several we tried, they gave middle gaps that did best in the fixed-$N$ searches of Section 4. No choice of ranges is perfect, and the final ranking of sequences never rests on this score alone.

Figure 1 and Table 1 show the effect on the choice of the gap after 301.

\begin{figure}[ht]
\centering
\includegraphics[width=0.9\textwidth]{figure1_gap_after_301.pdf}
\caption{Mean comparisons at $N = 8000$ for 1, 4, 10, 23, 57, 132, 301, $g$, $g'$, $g''$ as a function of $g$, with random $g'$, $g''$. Top: trailing ratios in (2, 3), as in \cite{ciura}. Bottom: the ranges used here. The five best candidates in each panel are circled. Each point is the mean of 30\,000 trials on the same permutations (standard error about 5).}\label{fig:1}
\end{figure}

\begin{table}[ht]
\centering
\caption{Best-scoring gaps after 301. \ensuremath{\Delta} is the excess in mean comparisons over the best candidate in the same column.}\label{tab:1}
\begin{tabular}{@{}ccccc@{}}
\toprule
Rank & Ratios (2, 3), (2, 3) & \ensuremath{\Delta} & Ratios [2.5, 2.9], [2.7, 3.3] & \ensuremath{\Delta} \\
\midrule
1 & 701 & 0 & 664 & 0 \\
2 & 758 & 7 & 644 & 26 \\
3 & 721 & 21 & 701 & 27 \\
4 & 710 & 29 & 626 & 32 \\
5 & 703 & 42 & 683 & 37 \\
\bottomrule
\end{tabular}
\end{table}

With ratios from (2, 3) the four best candidates are 701, 758, 721 and 710, the same four continuations of 301 that head Ciura's Table 4, and 644 is in 27th place. With the modified ranges the best candidates are smaller: 758, 721 and 710 drop to 8th to 10th place, and 644 is second. The score at this one step does not single out 644; that comes from extending several of the best candidates and comparing complete sequences at fixed $N$ (Section 5). Indeed 664, the best candidate at this step, performed significantly worse in complete sequences than 644 or 701.

\FloatBarrier
\subsection{Search procedure}\label{sec:3.3}

Middle gaps are added one at a time. For each beginning kept so far, the integers in a range of ratios above 2 are scored as candidates for the next gap, all on the same permutations and the same random endings. Sampling proceeds in rounds, and the worst candidates are dropped after each round, so that most are rejected after a handful of trials and nearly all the computation goes into separating the few best. This serves the purpose of Ciura's sequential test without following it exactly.

Because the score is imperfect, several of the best candidates are kept for each beginning, and each is extended in turn. After a few steps this yields up to several hundred beginnings, which are then ranked by the fixed-$N$ search described next. How many candidates were kept varied from one search to another.

\section{Fixed-$N$ sequences}\label{sec:4}

For each array size, the last three or four gaps were optimized at that size: endings were compared by the mean number of comparisons of the complete sequence, again discarding poor candidates early. The beginnings were treated as follows.

\emph{$N \le 362$.} Optimality was verified by exhaustive search for $N = 16$ and $N = 23$. For the other sizes we believe the sequences are optimal: each is better than every other sequence tested by more than four standard errors.

\emph{$512 \le N \le 10^6$.} Only the last six or seven gaps were searched; the earlier ones were taken from beginnings already known to be good. Separating the best sequences that differ only in their largest gaps by four standard errors would take far more computing time than was available, so these sequences aim to be optimal only up to the last gap ($N \le 5000$) or the last two or three ($N \ge 10^4$).

\emph{$N \ge 10^7$.} Only a subset of the candidate gaps could be scored at each step, and only the best one could be kept. These rows are the least reliable.

At every size above a few hundred, the number of possible sequences forces choices about how many beginnings to keep and how many gaps to search, and each choice may have excluded a better sequence. The computations ran on a 12-core laptop, typically 8 to 24 hours per array size for $N \ge 20\,000$ and less for smaller $N$. The code for the middle-gap search is available at \cite{repo}.

\section{Results}\label{sec:5}

\Needspace{10\baselineskip}
\subsection{Best-found sequences}\label{sec:5.1}

{\small
\begin{longtable}{@{}r >{\raggedright\arraybackslash}p{8.0cm} r r@{}}
\caption{Best-found gap sequences for the average number of comparisons.}\label{tab:2}\\
\toprule
\textbf{$N$} & \textbf{Gap sequence} & \textbf{Average comparisons} & \textbf{Samples} \\
\midrule
\endfirsthead
\toprule
\textbf{$N$} & \textbf{Gap sequence} & \textbf{Average comparisons} & \textbf{Samples} \\
\midrule
\endhead
\bottomrule
\endlastfoot
16 & 1, 5, 14 & 54.174 \ensuremath{\pm} 0.003 & 14 million \\
23 & 1, 4, 14 & 94.082 \ensuremath{\pm} 0.003 & 24 million \\
32 & 1, 4, 13 & 152.055 \ensuremath{\pm} 0.005 & 22 million \\
45 & 1, 4, 9, 33 & 247.27 \ensuremath{\pm} 0.01 & 10 million \\
64 & 1, 4, 9, 38, 62 & 399.11 \ensuremath{\pm} 0.01 & 12 million \\
91 & 1, 4, 9, 33, 86 & 639.33 \ensuremath{\pm} 0.015 & 12 million \\
128 & 1, 4, 9, 24, 85 & 1002.2485 \ensuremath{\pm} 0.0003 & 50 billion \\
181 & 1, 4, 10, 21, 70, 176 & 1564.88 \ensuremath{\pm} 0.03 & 8 million \\
256 & 1, 4, 10, 27, 89, 238 & 2428.52 \ensuremath{\pm} 0.05 & 8 million \\
362 & 1, 4, 10, 23, 67, 236, 355 & 3742.34 \ensuremath{\pm} 0.07 & 4 million \\
512 & 1, 4, 10, 23, 57, 189, 483 & 5735.004 \ensuremath{\pm} 0.006 & 1 billion \\
724 & 1, 4, 10, 23, 57, 145, 479, 719 & 8760.48 \ensuremath{\pm} 0.15 & 2 million \\
1000 & 1, 4, 10, 23, 57, 156, 409, 995 & 12929.6 \ensuremath{\pm} 0.2 & 2 million \\
2000 & 1, 4, 10, 23, 57, 132, 335, 1193, 1965 & 29481.6 \ensuremath{\pm} 0.4 & 2 million \\
3000 & 1, 4, 10, 23, 57, 132, 313, 1044, 2765 & 47449.2 \ensuremath{\pm} 0.5 & 2 million \\
5000 & 1, 4, 10, 21, 56, 125, 288, 699, 1917, 4898 & 85884.6 \ensuremath{\pm} 1 & 1 million \\
10\,000 & 1, 4, 10, 23, 57, 132, 301, 701, 1673, 5938, 9805 & 190\,445 \ensuremath{\pm} 2 & 660\,000 \\
20\,000 & 1, 4, 10, 23, 57, 132, 301, 644, 1445, 3779, 13163, 19715 & 418\,629 \ensuremath{\pm} 4 & 420\,000 \\
30\,000 & 1, 4, 10, 23, 57, 132, 301, 701, 1561, 3581, 11410, 28751 & 661\,025 \ensuremath{\pm} 7 & 270\,000 \\
50\,000 & 1, 4, 10, 23, 57, 132, 301, 701, 1504, 3263, 8399, 30113, 49256 & 1\,172\,010 \ensuremath{\pm} 10 & 240\,000 \\
100\,000 & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 7190, 17096, 60421, 98718 & 2\,534\,640 \ensuremath{\pm} 30 & 72\,000 \\
200\,000 & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 6847, 15263, 38373, 131941, 197312 & 5\,452\,800 \ensuremath{\pm} 50 & 57\,000 \\
500\,000 & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 6847, 14917, 32910, 85017, 297320, 489035 & 14\,902\,280 \ensuremath{\pm} 120 & 36\,000 \\
$10^6$ & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 6847, 14842, 32523, 72596, 170208, 601335, 988183 & 31\,729\,200 \ensuremath{\pm} 250 & 18\,000 \\
$10^7$ & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 6847, 14842, 31719, 68451, 147953, 323473, 701579, 1686297, 5942764, 9809324 & 381\,478\,000 \ensuremath{\pm} 2500 & 4000 \\
$10^8$ & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 6847, 14842, 31970, 68467, 147869, 316034, 667787, 1442593, 3085219, 6662519, 17234807, 60001006, 98743101 & 4\,458\,419\,000 \ensuremath{\pm} 30\,000 & 500 \\
$10^9$ & 1, 4, 10, 23, 57, 132, 301, 644, 1408, 3227, 6847, 14842, 31970, 68467, 147869, 316034, 667787, 1442593, 3085219, 6662519, 14349443, 30994463, 66950617, 167899094, 594000000, 981186611 & 51\,029\,440\,000 \ensuremath{\pm} 400\,000 & 64 \\
\end{longtable}
}

The small gaps settle as Ciura described: 1, 4, 10, 23, 57 is fixed from $N = 512$, 132 from $N = 2000$, and 301 from $N = 10^4$, with one exception at $N = 5000$ (Section 5.3).

Figure 2 shows the ratios of successive gaps for the best sequence found at $N = 10^6$ in each of three families (Sections 5.2 and 5.3). This is the largest size at which the search was thorough (Section 4). The families differ at the small gaps but agree closely from $k = 10$ on. The ratios fall to about 2.15, below the 2.25 of Tokuda's sequence \cite{tokuda} and of the common extension of Ciura's gaps, and begin to rise again four or five gaps before the largest.

\begin{figure}[H]
\centering
\includegraphics[width=0.85\textwidth]{figure2_gap_ratios.pdf}
\caption{The ratio $h_{k+1}/h_k$ of successive gaps in the best sequences found for $N = 10^6$ in three families (Tables 2 and 4). The vertical scale is chosen to show the middle gaps; ratios outside it are marked by triangles with their values.}\label{fig:2}
\end{figure}

Figure 3 shows the same ratios for the longest sequence, that for $N = 10^9$. Its gaps are less thoroughly optimized. Even so, the plateau is plain: from $k = 10$ to 21 the ratios stay between 2.11 and 2.17.

\begin{figure}[H]
\centering
\includegraphics[width=0.85\textwidth]{figure3_gap_ratios_1e9.pdf}
\caption{The ratio $h_{k+1}/h_k$ of successive gaps in the best sequence found for $N = 10^9$ (Table 2), drawn as in Figure 2.}\label{fig:3}
\end{figure}

The endings follow a pattern. In most rows the largest gap is about 0.98 $N$ and the one before it 0.6 $N$ to 0.66 $N$; for example 5938, 9805 at $N = 10^4$ and 594\,000\,000, 981\,186\,611 at $N = 10^9$.

\subsection{644 versus 701}\label{sec:5.2}

\begin{table}[ht]
\centering
\caption{Best-found sequences continuing 301 with 644 and with 701 (from Tables 2 and 4). A negative difference favours 644.}\label{tab:3}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$N$ & Best with 644 & Best with 701 & Difference & Relative \\
\midrule
20\,000 & 418\,629 \ensuremath{\pm} 4 & 418\,642 \ensuremath{\pm} 4 & $-13$ & $-3.1 \cdot 10^{-5}$ \\
30\,000 & 661\,070 \ensuremath{\pm} 7 & 661\,025 \ensuremath{\pm} 7 & $+45$ & $+6.8 \cdot 10^{-5}$ \\
50\,000 & 1\,172\,070 \ensuremath{\pm} 10 & 1\,172\,010 \ensuremath{\pm} 10 & $+60$ & $+5.1 \cdot 10^{-5}$ \\
100\,000 & 2\,534\,640 \ensuremath{\pm} 30 & 2\,534\,780 \ensuremath{\pm} 30 & $-140$ & $-5.5 \cdot 10^{-5}$ \\
200\,000 & 5\,452\,800 \ensuremath{\pm} 50 & 5\,452\,920 \ensuremath{\pm} 50 & $-120$ & $-2.2 \cdot 10^{-5}$ \\
500\,000 & 14\,902\,280 \ensuremath{\pm} 120 & 14\,902\,470 \ensuremath{\pm} 120 & $-190$ & $-1.3 \cdot 10^{-5}$ \\
$10^6$ & 31\,729\,200 \ensuremath{\pm} 250 & 31\,729\,800 \ensuremath{\pm} 250 & $-600$ & $-1.9 \cdot 10^{-5}$ \\
$10^7$ & 381\,478\,000 \ensuremath{\pm} 2500 & 381\,488\,000 \ensuremath{\pm} 2500 & $-10\,000$ & $-2.6 \cdot 10^{-5}$ \\
\bottomrule
\end{tabular}
\end{table}

The 644 family is ahead at six of the eight sizes, including all five from $10^5$ up; the 701 family is ahead at 30\,000 and 50\,000. Each difference exceeds its 95\% confidence interval, at $N = 500\,000$ only just, but none exceeds 7 parts in 100\,000. Each entry is also the best result of a search, and a more thorough search of either family could change the sign at any size. We conclude that 644 is at least as good a successor of 301 as 701 for large arrays, not that it belongs to an optimal sequence.

Section 3.2 explains why 644 was not noticed before: under trailing ratios from (2, 3) it is an unremarkable candidate.

\Needspace{10\baselineskip}
\subsection{Close alternatives}\label{sec:5.3}

{\small
\begin{longtable}{@{}r l >{\raggedright\arraybackslash}p{7.6cm} r@{}}
\caption{The best sequence found at each size under the stated restriction. Sample counts as in Table 2.}\label{tab:4}\\
\toprule
\textbf{$N$} & \textbf{Restriction} & \textbf{Gap sequence} & \textbf{Average comparisons} \\
\midrule
\endfirsthead
\toprule
\textbf{$N$} & \textbf{Restriction} & \textbf{Gap sequence} & \textbf{Average comparisons} \\
\midrule
\endhead
\bottomrule
\endlastfoot
5000 & no 288 & 1, 4, 10, 23, 57, 132, 301, 701, 1937, 4922 & 85889.3 \ensuremath{\pm} 1 \\
10\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 661, 1678, 5961, 9816 & 190\,473 \ensuremath{\pm} 2 \\
20\,000 & no 644 & 1, 4, 10, 23, 57, 132, 301, 701, 1561, 3981, 13096, 19679 & 418\,642 \ensuremath{\pm} 4 \\
20\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1473, 3779, 13137, 19717 & 418\,652 \ensuremath{\pm} 4 \\
30\,000 & no 701 & 1, 4, 10, 23, 57, 132, 301, 644, 1445, 3466, 11049, 28068 & 661\,070 \ensuremath{\pm} 7 \\
30\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1473, 3491, 11074, 28165 & 661\,110 \ensuremath{\pm} 7 \\
50\,000 & no 701 & 1, 4, 10, 23, 57, 132, 301, 644, 1445, 3466, 8502, 29871, 49232 & 1\,172\,070 \ensuremath{\pm} 10 \\
50\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1473, 3241, 8492, 29612, 49203 & 1\,172\,169 \ensuremath{\pm} 10 \\
100\,000 & no 1408 & 1, 4, 10, 23, 57, 132, 301, 644, 1445, 3123, 7088, 16700, 60278, 98713 & 2\,534\,750 \ensuremath{\pm} 30 \\
100\,000 & no 644 & 1, 4, 10, 23, 57, 132, 301, 701, 1504, 3230, 7294, 17098, 59751, 98033 & 2\,534\,780 \ensuremath{\pm} 30 \\
100\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1473, 3241, 7307, 17036, 60133, 98710 & 2\,534\,910 \ensuremath{\pm} 30 \\
200\,000 & no 644 & 1, 4, 10, 23, 57, 132, 301, 701, 1504, 3230, 6792, 15497, 37969, 131515, 197280 & 5\,452\,920 \ensuremath{\pm} 50 \\
200\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1399, 3136, 6891, 14872, 37993, 131711, 197239 & 5\,453\,490 \ensuremath{\pm} 50 \\
500\,000 & no 644 & 1, 4, 10, 23, 57, 132, 301, 701, 1504, 3263, 6895, 14844, 33561, 83411, 295834, 488475 & 14\,902\,470 \ensuremath{\pm} 120 \\
500\,000 & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1399, 3136, 6891, 14872, 32757, 85299, 294193, 488974 & 14\,904\,360 \ensuremath{\pm} 120 \\
$10^6$ & no 644 & 1, 4, 10, 23, 57, 132, 301, 701, 1504, 3263, 6895, 14844, 32103, 72531, 172538, 601252, 988144 & 31\,729\,800 \ensuremath{\pm} 250 \\
$10^6$ & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1399, 3136, 6891, 14872, 32757, 72916, 171396, 602790, 988184 & 31\,732\,000 \ensuremath{\pm} 250 \\
$10^7$ & no 644 & 1, 4, 10, 23, 57, 132, 301, 701, 1504, 3263, 6895, 14844, 32103, 68899, 148913, 320993, 691993, 1668637, 5943506, 9814289 & 381\,488\,000 \ensuremath{\pm} 2500 \\
$10^7$ & no 301 & 1, 4, 10, 21, 56, 125, 288, 630, 1473, 3116, 6727, 14414, 31381, 67937, 147125, 321173, 688577, 1680274, 5951450, 9817568 & 381\,512\,000 \ensuremath{\pm} 2500 \\
\end{longtable}
}

The beginning 1, 4, 10, 21, 56, 125, 288 is third in Ciura's Table 4, and Ciura suggested (personal communication) that it might overtake the 301 family for large arrays. It gives the best sequence found at $N = 5000$. At every larger size it is behind both 301 families, by 5 to 15 parts in 100\,000 relative to the best sequence found. Its best continuations begin 288, 630, with a ratio of 2.19, close to 644/301 = 2.14.

Other continuations are also close; at $N = 10^5$ the best sequence without 1408 is 4 parts in 100\,000 behind. The middle gaps are thus not sharply determined at the precision this search can resolve.

\subsection{Comparison with general-purpose sequences}\label{sec:5.4}

Table 5 compares the best-found fixed-$N$ sequences with general-purpose sequences: those from the literature, and three that the author posted in 2025 \cite{so}, known informally as machoota1504, machoota1541 and machoota1636. Each entry is the excess of the mean number of comparisons over that of the Table 2 sequence for the same $N$, in percent. In the first five columns the sequences are truncated to the gaps below $N$. In the last two, the last three or four gaps of each sequence were first re-optimized for $N$ by the ending search of Section 4, with the earlier gaps left unchanged; this shows how good the earlier gaps of each sequence are when the ending is not a handicap. The last two rows are controls. One is the $N = 10^9$ sequence of Table 2 treated in the same way; it was not designed to be truncated. The other is the Table 2 sequence for $N$ itself, with its last three gaps replaced by untuned ones (ratio 2.25) and then re-optimized like the rest; its excess measures what the short tuning runs leave unrecovered.

The sequences compared are the following; the gaps not listed are 1, 4, 10, 23, 57, 132, 301, 701.

\begin{itemize}
\item \emph{Tokuda} \cite{tokuda}: $h_k = \lceil (9 \cdot (9/4)^k - 4)/5 \rceil$, $k \ge 0$.
\item \emph{Lee} \cite{lee}: $h_k = \lceil (\gamma^k - 1)/(\gamma - 1) \rceil$, $k \ge 1$, with $\gamma = 2.243609061420001$.
\item \emph{Skean et al.} \cite{skean}: 1, then $\lfloor 4.0816 \cdot 8.5714^{k/2.2449} \rfloor$, $k \ge 0$.
\item \emph{Ciura, then $\times 2.25$}: Ciura's gaps, then $h_{k+1} = \lfloor 2.25\, h_k \rfloor$.
\item \emph{1636 continuation} \cite{informal}: 1636, 3655, 8166, 18246, 40768, 91092, 203535, 454778, 1016155, 2270496, 5073196, 11335549, 25328150, 56593218.
\item \emph{Modified 1636} \cite{informal}: 1636, 3657, 8172, 18235, 40764, 91064, 203519, 454741, 1016156, 2270499, 5073398, 11335582, 25328324, 56518561.
\item \emph{AutoLDE 1524} \cite{informal}: 1524, 3385, 7343, 16277, 35245, 77641, 168356, 371037, 826601, 1801365, 3985424, 8636511, 19297925, 42608009, 93923600.
\item \emph{machoota1504} \cite{so}: 1504, 3263, 7196, 15948, 34644, 74428, 162005, 347077, 745919, 1599893, 3446017, 7434649, 15933053, 35371377, 78524456.
\item \emph{machoota1541} \cite{so}: 1541, 3498, 7699, 17041, 37835, 81907, 179433, 392867, 858419, 1883473, 4081849, 9002887, 19782319, 43916748, 97495180.
\item \emph{machoota1636} \cite{so}: 1636, 3659, 8129, 18118, 40354, 89129, 197803, 443557, 973657, 2131981, 4697153, 10528127, 23135351, 51360479.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Excess comparisons over the best-found fixed-$N$ sequence, in percent. Standard errors are at most 0.01 (truncated) and 0.002 (tuned).}\label{tab:5}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
 & \multicolumn{5}{c}{Truncated, $N =$} & \multicolumn{2}{c}{Ending tuned, $N =$} \\
\cmidrule(lr){2-6}\cmidrule(l){7-8}
Sequence & $10^4$ & $10^5$ & $10^6$ & $10^7$ & $10^8$ & $10^5$ & $10^6$ \\
\midrule
Tokuda \cite{tokuda} & 1.14 & 1.16 & 1.04 & 0.94 & 0.84 & 0.57 & 0.71 \\
Lee \cite{lee} & 1.06 & 0.87 & 0.71 & 0.63 & 0.54 & 0.50 & 0.47 \\
Skean et al. \cite{skean} & 0.85 & 1.54 & 2.18 & 2.79 & 3.18 & 1.10 & 1.74 \\
Ciura, then $\times 2.25$ & 0.49 & 0.37 & 0.47 & 0.68 & 0.69 & 0.11 & 0.21 \\
1636 continuation \cite{informal} & 0.41 & 0.37 & 0.31 & 0.39 & 0.41 & 0.09 & 0.19 \\
Modified 1636 \cite{informal} & 0.41 & 0.33 & 0.25 & 0.33 & 0.33 & 0.10 & 0.14 \\
AutoLDE 1524 \cite{informal} & 0.65 & 0.54 & 0.48 & 0.42 & 0.33 & 0.11 & 0.18 \\
machoota1504 \cite{so} & 0.69 & 0.46 & 0.40 & 0.35 & 0.23 & 0.04 & 0.03 \\
machoota1541 \cite{so} & 0.51 & 0.41 & 0.32 & 0.27 & 0.18 & 0.04 & 0.07 \\
machoota1636 \cite{so} & 0.42 & 0.33 & 0.23 & 0.26 & 0.27 & 0.05 & 0.10 \\
\midrule
Table 2, $N = 10^9$ & 0.78 & 0.62 & 0.50 & 0.39 & 0.30 & 0.03 & 0.03 \\
Table 2, same $N$, ending replaced & -- & -- & -- & -- & -- & 0.01 & 0.02 \\
\bottomrule
\end{tabular}
\end{table}

Truncated, the best general-purpose sequences need 0.2\% to 0.4\% more comparisons than the fixed-$N$ sequences, and Tokuda's about 1\% more. The truncated Table 2 sequence is somewhat worse than the best of them. Good general-purpose sequences tend to have somewhat larger ratios between middle gaps than the fixed-$N$ sequences: when a sequence is truncated its last gaps cannot be adjusted to $N$, and larger ratios throughout partly make up for this.

With tuned endings the excess shrinks, but it does not vanish. At $N = 10^6$ the earlier sequences that start with Ciura's gaps remain 0.14\% to 0.21\% behind, the machoota sequences 0.03\% to 0.10\%, and the 644 middle gaps 0.03\%. The middle gaps therefore matter, and more so as $N$ grows, although less than the endings. The tuning runs for Table 5 took 8 minutes ($N = 10^5$) and 24 minutes ($N = 10^6$) per sequence rather than many hours, and even the fixed-$N$ sequence itself, re-tuned in this way, stays 0.01\% to 0.02\% short of its Table 2 form. Differences of that size in the tuned columns are therefore not significant. Sequences that do not start with Ciura's gaps are 0.5\% or more behind.

\section{Growth of the number of comparisons}\label{sec:6}

Ciura expected that sequences for about $10^5$ elements might allow a hypothesis on whether Shellsort can be $\Theta(N \log N)$ on the average; Du and Wan \cite{duwan} have since claimed that it can. For the sequences of Table 2 the number of comparisons per element, $C/N$, is 31.73, 38.15, 44.58 and 51.03 at $N = 10^6$, $10^7$, $10^8$ and $10^9$. The increases per factor of ten are 6.419, 6.436 and 6.445. Over this range $C/N$ is thus nearly linear in $\ln N$, with a slope of about 2.8, or 1.94 per doubling of $N$.

The increases grow by 0.4\% over three decades. Since the sequences for $10^8$ and $10^9$ are the least optimized, the increases for optimal sequences would be, if anything, smaller. Measurements over such a range cannot determine the asymptotic growth. At $N = 10^9$ the best-found sequence uses 1.79 times the information-theoretic minimum of $\log_2 N!$ comparisons.

\section{Conclusion}\label{sec:7}

Ciura's method of rating middle gaps by random endings extends to arrays six orders of magnitude larger than those he studied, once the distribution of the endings is adjusted. The search then finds 644 as a successor of 301 at least as good as 701 for large arrays, and best-found sequences up to $N = 10^9$. Most of the improvement over general-purpose sequences comes from tuning the last gaps to $N$; with the endings tuned alike, earlier sequences built on Ciura's gaps remain 0.1\% to 0.2\% behind at $N = 10^6$. The competing families lie within about 1 part in 10\,000 of one another, so further gains from better middle gaps are likely to be very small.

The results have clear limits. Nothing is proved; the searches were pruned by choices that cannot all be recorded; and only comparisons on random permutations were optimized. Open questions include whether 644 or 701 belongs to the optimal sequence, whether the middle ratio converges, and how to choose the last gaps by a simple rule for arbitrary $N$. The worst case, where the best sequences are quite different, is treated in a companion paper \cite{worstpaper}.

\section*{Acknowledgments}

I thank Marcin Ciura for his suggestions and encouragement, and Aphitorite, PCBoy and other members of an online sorting-algorithms community for helpful discussions about Shellsort gap sequences.

\emph{Use of AI tools.} An AI assistant (Claude, Anthropic) was used to help draft the text and to run the experiments behind Figure 1 and Tables 1 and 5. The author reviewed all content and is responsible for it.


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 1pt}
\bibitem{shell} D.~L. Shell. A high-speed sorting procedure. \emph{Communications of the ACM} 2(7):30--32, 1959. doi:10.1145/368370.368387
\bibitem{ciura} M.~Ciura. Best increments for the average case of Shellsort. In \emph{Fundamentals of Computation Theory (FCT 2001)}, LNCS 2138, pages 106--117. Springer, 2001. doi:10.1007/3-540-44669-9\_12
\bibitem{lee} Y.~W. Lee. Empirically improved Tokuda gap sequence in Shellsort. arXiv:2112.11112, 2021.
\bibitem{skean} O.~Skean, R.~Ehrenborg, and J.~W. Jaromczyk. Optimization perspectives on Shellsort. arXiv:2301.00316, 2023.
\bibitem{informal} Informal gap-sequence posts: Aphitorite, ``1636 continuation'', \url{https://pastebin.com/EeatCE5f}; ``modified 1636 continuation'', \url{https://pastebin.com/6Svr0T9Y}; PCBoy, ``AutoLDE 1524'', \url{https://pastebin.com/PgCmy7N9}. See also \url{https://sortingalgos.miraheze.org/wiki/Shellsort} and \url{https://stackoverflow.com/questions/2539545}. All accessed 2025--2026.
\bibitem{jlv} T.~Jiang, M.~Li, and P.~Vit\'anyi. A lower bound on the average-case complexity of Shellsort. \emph{Journal of the ACM} 47(5):905--911, 2000. doi:10.1145/355483.355488
\bibitem{tokuda} N.~Tokuda. An improved Shellsort. In \emph{Algorithms, Software, Architecture: Information Processing 92}, IFIP Transactions A-12, pages 449--457. North-Holland, 1992.
\bibitem{repo} M.~Dokken. ShellSort: code and tables. \url{https://github.com/mkdokken/ShellSort}, 2025--2026.
\bibitem{so} M.~Dokken (``machoota''). Answer to ``Fastest gap sequence for shell sort?'', Stack Overflow, 2025. \url{https://stackoverflow.com/a/79637484}
\bibitem{worstpaper} M.~Dokken. Worst-case-optimal Shellsort gap sequences for up to 47 elements, and best-found sequences for up to 512. Hexagon preprint hexagon:2612.00609, 2026. \url{https://hexagonmath.org/2612.00609}
\bibitem{duwan} C.~Du and Z.~Wan. Shellsort with $O(n \log n)$ average-case complexity. arXiv:2611.27671, 2026.
\end{thebibliography}
\end{document}